\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{placeins}
\usepackage[obeyspaces,spaces]{url}
\usepackage[hidelinks]{hyperref}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\dg}{deg}
\newcommand{\Irr}{\mathrm{Irr}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\rx}[1]{\textsf{#1}}

\title{Every decomposable elementary flux mode is a sum of two others}

\author{}
\date{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\newcommand{\scope}[1]{\par\smallskip{\small\noindent\textbf{Scope.} #1\par}\smallskip}
\newcommand{\idea}[1]{\par\smallskip\noindent\textit{Idea of the proof.} #1\par}
\begin{document}
\maketitle\vspace{-2em}

\begin{abstract}
Wieder's Conjecture~5.2.1 (2024) asks whether two summands always suffice when an elementary flux mode (EFM) can be written as a positive combination of other EFMs. We prove that they do, over any ordered field. For any fixed set of EFM ray representatives, both summands can be chosen from that set, with all three supports pairwise distinct. In every such split, the two modes carry opposite fluxes on a reversible reaction unused by their sum. Deleting that reaction removes both modes but preserves the sum as an EFM.

We test for a split by asking whether a steady-state direction can change two active fluxes in different proportions while preserving every irreversible zero. In a suitable plane, the largest and smallest ratios of the direction to the target determine the two summands. The degree of a mode is the dimension of its smallest face in the flux cone. Both summands can have strictly smaller degree precisely when the target's degree exceeds the lineality dimension by at least two. Iterating the split gives a binary tree of bounded depth. Lean~4 verifies the decomposition, degree and cancellation theorems. The cost analysis and network examples lie outside the formal proof. In \emph{Escherichia coli} core metabolism, the two modes run phosphoglucose isomerase in opposite directions.

\end{abstract}

\section{Introduction}

An elementary flux mode (EFM) uses a minimal set of reactions. Remove any one of them and the remaining reactions in that set cannot carry a nonzero steady-state flux. How, then, can two other modes add up to it?

Consider three reactions with steady-state balance $v_1+v_3=v_2$. The first two fluxes must be nonnegative. The third reaction is reversible, so its flux can have either sign. Then
\[
  \underbrace{(1,1,0)}_{e}
  =\underbrace{(1,0,-1)}_{x}+\underbrace{(0,1,1)}_{y}.
\]
Each vector uses two reactions, and no single reaction can balance on its own. All three modes are therefore elementary. The third reaction runs in opposite directions in $x$ and $y$. Its two fluxes cancel. Wieder asked whether two modes always suffice whenever a decomposition exists.

\paragraph{Flux cones.}
Let $\cR$ be a finite set of reactions and $S$ a stoichiometric matrix over an ordered field $\K$, such as $\mathbb Q$ or $\mathbb R$. Write $\Irr$ for the irreversible reactions. We keep a single signed coordinate for each reversible reaction. The steady-state flux cone is
\[
  C=\{v\in\K^{\cR} : Sv=0,\ v_i\ge 0 \text{ for all } i\in\Irr\}.
\]
The \emph{support} $\supp v=\{r:v_r\ne0\}$ records the reactions used by $v$.
An EFM is a nonzero $e\in C$ for which no nonzero vector in $C$ has support strictly contained in $\supp e$ \cite{SchusterHilgetag1994}.

In a \emph{conformal} sum, each summand vanishes wherever the sum does and agrees in sign with the sum wherever the summand is active. Support minimality rules out a conformal decomposition into modes with different supports \cite[Prop.~5]{MullerRegensburger2016}. If all reactions are irreversible, every positive sum is conformal. The example above shows what changes when cancellation is possible.

\paragraph{The question.}

Wieder \cite[\S2.5, \S5.2, Eq.~(5.1)]{WiederThesis2024} chooses a set $E$ with one representative for
each EFM support that meets $\Irr$ and a pair of opposite representatives for each purely reversible support. A nontrivial decomposition of $e\in E$ uses strictly positive coefficients and summands
in $E$, with the supports of all summands and $e$ pairwise distinct.

\begin{quote}
\textbf{Conjecture 5.2.1} (Wieder, 2024, p.~77, paraphrased).
If $e\in E$ admits a nontrivial decomposition, then it admits one with exactly two terms.
\end{quote}

Wieder's Theorem~5.4.13 obtains a support inclusion after cancellation when all reactions are
reversible. Here we prove equality of the flux vectors with any choice of irreversible reactions.
We first allow repeated supports among the summands and exclude only positive multiples of the target
(Definition~\ref{def:decomp}). We then recover the precise representative-set assertion.

To find a split, look for a steady-state direction that changes the active fluxes in different proportions. In the example, the direction $w=(0,1,1)$ changes the second active flux while leaving the first fixed. The ratios $w_r/e_r$ on the two active reactions are $0$ and $1$. Theorem~\ref{thm:main} turns this observation into a test.

\begin{theorem}\label{thm:main}
Let $\K$ be an ordered field, $S$ a matrix over $\K$ with column set $\cR$, $\Irr\subseteq\cR$, and $e$ an
EFM of the flux cone $C$. The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $e$ is decomposable.
\item $e=\alpha a+\beta b$ with $\alpha,\beta>0$ and EFMs $a,b$, neither of which is a positive
      multiple of $e$.
\item There is a vector $w$ with $Sw=0$ and $w_i=0$ for every $i\in\Irr$ with $e_i=0$, such that the ratio
      $w_r/e_r$ is not constant on $\supp e$.
\end{enumerate}
In particular, every EFM is either indecomposable or a positive sum of exactly two other EFMs.
For any set $E$ consisting of EFMs and meeting every ray $\K_{>0}v$ generated by an EFM $v$, the two summands
$a,b$ in (b) may be chosen in $E$ with $\supp a,\supp b,\supp e$ pairwise distinct.
This includes Wieder's conjecture when the target and the initial summands belong to $E$ and
have pairwise distinct supports.
\end{theorem}

Positive rescaling preserves elementarity, so we can write $x=\alpha a$ and $y=\beta b$. To test~(c), take a basis of the steady-state subspace obtained by fixing the irreversible zeros of $e$. If every basis vector has constant ratios on $\supp e$, so does every linear combination. Thus it suffices to find two unequal ratios in one basis vector.

\idea{Lemma~\ref{lem:span} adjusts $w$ until the common zeros of $e$ and $w$ cut out a plane. Proposition~\ref{prop:split} then constructs $x$ and $y$ by making one vanish at a maximum ratio and the other at a minimum (Figure~\ref{fig:split}). In the opening example the plane is already the entire steady-state space.}

\scope{Lean proves the equivalences in \lean{two_decomposition_theorem} and \lean{decomposable_iff_criterionH}. The representative-set results are \lean{split_in_representatives} and, under Wieder's stricter input convention, \lean{wieder_conjecture} (Appendix~\ref{sec:lean}, Table~\ref{tab:lean}).}

\paragraph{When can both degrees decrease?}
The \emph{degree} of $e$ is the dimension of the smallest face of $C$ containing $e$ \cite{WHB2023}. The \emph{lineality space} consists of steady states that can run in either direction, so all their irreversible coordinates vanish. Write $t$ for its dimension. Over the reals, Wieder, Henk and Bockmayr proved that an EFM of degree $k\ge t+2$ is a positive combination of between two and $k$ EFMs of smaller degree \cite[Cor.~6.3]{WHB2023}. See also \cite{WiederBockmayr2024}.

For $k\ge t+2$ we can always attain the lower bound of two. Restricting the ratio test to the active irreversible reactions forces each summand to acquire a new irreversible zero.

\begin{theorem}\label{thm:degree}
Let $e$ be an EFM and $t$ the dimension of the lineality space of $C$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\dg e\ge t+2$, then $e=x+y$ with EFMs $x,y$ of strictly smaller degree, neither a positive
      multiple of $e$. In particular $e$ is decomposable.
\item If $\dg e\le t+1$, then $e$ is not a positive combination of vectors of $C$ that all have strictly
      smaller degree.
\end{enumerate}
\end{theorem}

\idea{If every direction changes the active irreversible fluxes in the same proportion, subtracting a multiple of $e$ leaves only reversible flux. The face then has dimension at most $t+1$.}
\scope{Lean proves both parts in \lean{two_decomposition_lower_degree} and
\lean{memo_not_lower_degree}.}

An EFM of degree at most $t+1$ can still split, but at least one summand must retain its degree (Section~6).

Each split in Theorem~\ref{thm:degree}(i) lowers both degrees by at least one. Repeating the construction until every leaf has degree at most $t+1$ gives a binary tree of depth at most $\max\{0,\dg e-t-1\}$ (Corollary~\ref{cor:cascade}).

Section~\ref{sec:switch} returns to the cancellation in the opening example. Every two-term decomposition has a reversible reaction that the summands use in opposite directions and the target leaves idle. Example~\ref{ex:ecoli} identifies this reaction in \emph{E.~coli}. Appendix~\ref{sec:lean} lists the results checked in Lean~4.

\begin{center}
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
Result & Location & Status \\
\midrule
Two-term criterion and representatives & Theorem~\ref{thm:main} & Lean \\
Minimal face & Section~2 & Lean \\
Degree threshold and cascade & Theorem~\ref{thm:degree}, Corollary~\ref{cor:cascade} & Lean \\
Switch, sign and deletion tests & Section~\ref{sec:switch} & Lean \\
Linear algebra cost and geometric remarks & Section~4 & Conventional \\
Two network examples & Section~\ref{sec:switch} & Exact arithmetic \\
\bottomrule
\end{tabularx}
\end{center}

\section{Setting and two basic lemmas}

Fix an ordered field $\K$ (for example $\mathbb{Q}$ or $\mathbb{R}$), a finite reaction set $\cR$, a
matrix $S$ with columns indexed by $\cR$, and $\Irr\subseteq\cR$. Write $N=\ker S$. For a vector $v$
let $Z(v)=\cR\setminus\supp v$ be its zero set, and for $A\subseteq\cR$ let
\[
  N_A=\{w\in N : w_j=0 \text{ for all } j\in A\}.
\]
Then $N_A$ is a linear subspace, and $A\subseteq A'$ implies $N_{A'}\subseteq N_A$. Which zeros of $e$ must a decomposition preserve? At an irreversible reaction, nonnegative contributions can sum to zero only if each vanishes. At a reversible reaction they can cancel. This distinction leads to the space
\[
  D(e)=N_{Z(e)\cap\Irr}.
\]
For $e\in C$, set $\dg e=\dim D(e)$. The geometric definition
\cite{WHB2023} gives the same degree over any ordered field, as we now verify.

\paragraph{Minimal face and its span.}
A conic face is a subcone of $C$ closed under taking summands in $C$. Thus whenever
$u,v\in C$ and $u+v$ belongs to the face, so do $u$ and $v$. We claim that
$F=C\cap D(e)$ is the least such face containing $e$ and that $\spn F=D(e)$.

\begin{proof}
The zero constraints defining $F$ are preserved by addition and nonnegative scaling.
Since all the constrained coordinates are irreversible, each zero of a sum forces both
summands to vanish there. Hence $F$ is a conic face containing $e$.

For $w\in D(e)$ choose $B>0$ bounding $|w_i|/e_i$ for every irreversible $i$ with $e_i>0$.
There are only finitely many ratios, and $B=1$ works if there are none.
At every remaining irreversible coordinate both $e$ and $w$ vanish.
Thus $Be\pm w\in F$. For $w\in F$, the decomposition $Be=w+(Be-w)$ puts $w$
in every conic face containing $e$. This proves minimality.
For arbitrary $w\in D(e)$, subtract the two vectors $Be\pm w$ and divide by two
to obtain $w\in\spn F$. The reverse inclusion follows since $D(e)$ is a subspace.
\end{proof}
\scope{Lean proves the face property, minimality and span equality for every $e\in C$
in \lean{minimal_face_span}.} The lineality space of $C$ is $L=N_{\Irr}$, and $t=\dim L$.

\begin{definition}\label{def:decomp}
An EFM $e$ is \emph{decomposable} if $e=\sum_{s=1}^{n}\lambda_s e_s$ with $\lambda_s>0$ and EFMs $e_s$,
none of which is a positive multiple of $e$. When $n=2$ we call this a \emph{two-term decomposition} and say that $e$ is \emph{$2$-decomposable}.
\end{definition}

\begin{lemma}[support spaces]\label{lem:line}
A vector $v\in C\setminus\{0\}$ is an EFM if and only if $N_{Z(v)}=\K v$.
\end{lemma}
\idea{If two independent directions fit on one support, move until a coordinate first vanishes.}
\scope{Lean proves both directions in \lean{isEFM_iff_line}.}

\begin{proof}
Suppose $N_{Z(v)}=\K v$, and let $u\in C\setminus\{0\}$ with $\supp u\subseteq\supp v$. Then $u\in
N_{Z(v)}$, so $u=cv$ with $c\neq 0$, and $\supp u=\supp v$. Hence $v$ is an EFM.

Conversely, let $v$ be an EFM. Suppose $u\in N_{Z(v)}$ is not a multiple of $v$. Then $u\ne 0$. Among
the indices $j$ with $u_j\neq 0$ (all of them lie in $\supp v$) choose $j_0$ minimising $|v_j|/|u_j|$,
and put $\gamma=v_{j_0}/u_{j_0}$ and $x=v-\gamma u$. For every $j$ we have $|\gamma u_j|\le|v_j|$, so $x_j$
is $0$ or has the sign of $v_j$. Hence $x_i\ge 0$ for $i\in\Irr$ and $x\in C$. Moreover
$\supp x\subseteq\supp v\setminus\{j_0\}$, and $x\ne 0$ because $u$ is not a multiple of $v$. This
contradicts the minimality of $\supp v$. Hence $N_{Z(v)}=\K v$.
\end{proof}

For an EFM, fixing \emph{all} its zeros leaves just the line $\K e$. Fixing only its irreversible zeros leaves $D(e)$, of dimension $\dg e$. In the opening example, fixing $v_3=0$ forces $v_1=v_2$. Releasing that one reversible coordinate restores the whole plane.

\begin{lemma}[face lemma]\label{lem:face}
If $e=\sum_{s}\lambda_s v_s$ with $\lambda_s>0$ and $v_s\in C$, then every $v_s$ lies in $D(e)$.
\end{lemma}
\idea{At an irreversible zero no positive term can cancel another.}
\scope{Lean proves \lean{face_of_decomposition} for finite positive sums of cone vectors.}

\begin{proof}
Let $i\in\Irr$ with $e_i=0$. Then $0=\sum_s\lambda_s(v_s)_i$, and every term is nonnegative. So every
term vanishes, and $(v_s)_i=0$.
\end{proof}

\section{Necessity of the ratio condition}

For an EFM $e$ and a vector $w$, the \emph{ratio profile} of $w$ is the function $r\mapsto w_r/e_r$ on
$\supp e$. For a nonempty set $T\subseteq\supp e$, a vector $w\in D(e)$ is a \emph{$T$-good direction}
for $e$ if its ratio profile is not constant on $T$. A \emph{good direction} is a $\supp e$-good
direction. Condition~(c) of Theorem~\ref{thm:main} says exactly that $e$ has a good direction. We allow a subset $T$ because Section~6 tests the ratios only on active irreversible reactions, taking $T=\supp e\cap\Irr$.

\begin{proposition}\label{prop:necessity}
Every decomposition of an EFM $e$ contains at least one summand that is a good direction for $e$.
\end{proposition}
\idea{If every ratio profile were constant, some constant would be positive, forcing a forbidden summand.}
\scope{Lean identifies a summand witnessing ratio variation in \lean{good_summand}.}

\begin{proof}
Let $e=\sum_{s=1}^{n}\lambda_s e_s$ be a decomposition. Every $e_s$ lies in $D(e)$ by
Lemma~\ref{lem:face}. Suppose that no $e_s$ is a good direction. Then for each $s$ there is $c_s\in\K$
with $(e_s)_r=c_s e_r$ for all $r\in\supp e$.

We claim that $c_s\le 0$ for every $s$. Suppose $c_s>0$. Then $\supp e\subseteq\supp e_s$. Because $e_s$
is an EFM and $e\in C\setminus\{0\}$, minimality of $\supp e_s$ gives $\supp e_s=\supp e$. So $e_s$ and
$c_se$ agree on $\supp e$ and both vanish outside it. Hence $e_s=c_se$ is a positive multiple of $e$,
which a decomposition excludes.

Now fix $k\in\supp e$. Comparing the $k$-th coordinates gives
$e_k=\sum_s\lambda_s c_s e_k$, that is, $\sum_s\lambda_sc_s=1$. But every term $\lambda_sc_s$ is
$\le 0$, a contradiction.
\end{proof}

\section{Constructing the two modes}

The extreme ratios will give two feasible vectors as long as $T$ includes every active irreversible reaction. Why should those vectors be elementary? By Lemma~\ref{lem:line}, we need their support spaces to be lines. We first arrange that the zeros shared by both summands leave just a plane. One additional zero for each summand then cuts that plane down to a line.

For a $T$-good direction $w$ of $e$ write
\[
  A(w)=Z(e)\cap Z(w)
\]
for the common zero set. Since $w\in D(e)$, we have $Z(e)\cap\Irr\subseteq A(w)$, and therefore
$N_{A(w)}\subseteq D(e)$. Both $e$ and $w$ lie in $N_{A(w)}$, so $\spn(e,w)\subseteq N_{A(w)}$.

\begin{lemma}[span lemma]\label{lem:span}
Let $T\subseteq\supp e$ be nonempty. If an EFM $e$ has a $T$-good direction, then it has a $T$-good
direction $w$ with $N_{A(w)}=\spn(e,w)$.
\end{lemma}
\idea{Maximise the common zeros while preserving ratio variation. Any third independent direction would allow one more zero.}
\scope{Lean proves \lean{exists_good_spanning} by a finite maximum argument.}

\begin{proof}
Choose a $T$-good direction $w$ for which $|A(w)|$ is as large as possible; this is possible because
$|A(w)|\le|\cR|$. We show that every $z\in N_{A(w)}$ lies in $\spn(e,w)$.

\emph{Step 1.} There is $j\in Z(e)$ with $w_j\ne 0$. Otherwise $w\in N_{Z(e)}$, so $w$ is a multiple of
$e$ by Lemma~\ref{lem:line}, and its ratio profile is constant.

\emph{Step 2.} Put $z'=z-(z_j/w_j)\,w$. Then $z'\in N_{A(w)}$ and $z'_j=0$, so $Z(e)\cap Z(z')$
contains $A(w)\cup\{j\}$, which is strictly larger than $A(w)$ because $w_j\ne 0$. Also $z'\in D(e)$.
By the maximality of $|A(w)|$, the vector $z'$ is not $T$-good. So there is $c\in\K$ with
$z'_r=ce_r$ for all $r\in T$.

\emph{Step 3.} Put $y=z'-ce$. Then $y\in N_{A(w)}$ and $y$ vanishes on $T$. Suppose $y_{j'}\neq 0$ for
some $j'\in Z(e)$. Then $j'\notin A(w)$ because $y$ vanishes on $A(w)$; hence $w_{j'}\neq 0$. Put
$w'=w-(w_{j'}/y_{j'})\,y$. Then $w'\in D(e)$, and $w'$ agrees with $w$ on $T$, so $w'$ is $T$-good. Both
$w$ and $y$ vanish on $A(w)$, and $w'_{j'}=0$. So $A(w')\supseteq A(w)\cup\{j'\}$, which contradicts the
maximality of $|A(w)|$. Therefore $y$ vanishes on $Z(e)$, so $y\in N_{Z(e)}=\K e$ by
Lemma~\ref{lem:line}. Since $y$ vanishes on $T\ne\emptyset$ and $e$ does not, $y=0$, and
\[
  z=ce+\frac{z_j}{w_j}\,w\in\spn(e,w). \qedhere
\]
\end{proof}

\begin{remark}[a finite reduction in the field-operation model]\label{rem:algo}
Start with any $T$-good direction $w$. If $N_{A(w)}=\spn(e,w)$, stop. Otherwise choose $z\in N_{A(w)}\setminus\spn(e,w)$ and eliminate coordinate $j$ as in Step~2. If $z'$ is $T$-good, use it as the next direction. If not, the residual $y=z'-ce$ in Step~3 is nonzero because $z$ lies outside the plane. It vanishes on $T$, so Lemma~\ref{lem:line} forces it to be nonzero at some zero $j'$ of $e$. Use $w'=w-(w_{j'}/y_{j'})y$ instead.

Either choice preserves every common zero and adds a coordinate where the old $w$ was nonzero. That coordinate functional is therefore
nonzero on $N_{A(w)}$, and the dimension of $N_{A(w)}$ drops by at least one. As
$2\le\dim N_{A(w)}\le\dim D(e)=\dg e$, the loop stops after at most $\dg e-2$ rounds, each consisting of
a polynomial number of field operations and comparisons by Gaussian elimination on the input
matrix and added coordinate equations. The procedure requires no EFM enumeration.
To find an initial $T$-good direction or certify that none exists, test a basis of $D(e)$. The vectors with constant profile on $T$ form a linear subspace.
\scope{Lean proves strict progress is possible and bounds chains of good directions with strictly
growing common zero sets in \lean{pivot_progress} and \lean{pivot_chain_bound}. The particular choice of
pivots and the operation count are conventional. We make no bit-complexity claim.}
\end{remark}

\begin{proposition}[extremal-ratio split]\label{prop:split}
Let $e$ be an EFM, let $T$ satisfy $\supp e\cap\Irr\subseteq T\subseteq\supp e$, and let $w$ be a $T$-good
direction with $N_{A(w)}=\spn(e,w)$. Write $\rho_r=w_r/e_r$ for $r\in\supp e$, choose $k,m\in T$ with
\[
  \rho_k=\max_{r\in T}\rho_r,\qquad \rho_m=\min_{r\in T}\rho_r,
\]
and put $g=\rho_k-\rho_m>0$ and
\[
  x=\frac{\rho_k\,e-w}{g},\qquad y=\frac{w-\rho_m\,e}{g}.
\]
Then $e=x+y$, both $x$ and $y$ are EFMs, $x_k=0=y_m$, and neither $x$ nor $y$ is a positive multiple
of $e$.
\end{proposition}
\idea{At each extreme, one more coordinate vanishes. Its zero cuts a line out of the chosen plane.}
\scope{Lean proves \lean{explicit_split} using the two bounding ratios. The formulas above identify its witnesses.}

\begin{proof}
Clearly $g>0$, because the ratio profile of $w$ is not constant on $T$, and $x+y=(\rho_k-\rho_m)e/g=e$.
For $r\in\supp e$ we have $w_r=\rho_re_r$, hence
\begin{equation}\label{eq:coords}
  x_r=\frac{\rho_k-\rho_r}{g}\,e_r,\qquad y_r=\frac{\rho_r-\rho_m}{g}\,e_r .
\end{equation}
In particular $x_k=0$, $y_m=0$, $x_m=e_m\neq 0$ and $y_k=e_k\neq 0$.

\emph{Cone membership.} We included all active irreversible reactions in $T$ so that both coefficients in \eqref{eq:coords} are nonnegative at every such reaction. Both $x$ and $y$ lie in $N$. Let $i\in\Irr$. If $e_i=0$, then $w_i=0$ because
$w\in D(e)$, so $x_i=y_i=0$. If $e_i\ne 0$, then $e_i>0$, $i\in T$ and $\rho_m\le\rho_i\le\rho_k$, so
$x_i,y_i\ge 0$ by \eqref{eq:coords}. Hence $x,y\in C$, and both are nonzero.

\emph{Elementarity.} Let $z\in N_{Z(x)}$. Since $e$ and $w$ vanish on $A(w)$, so does $x$; thus
$A(w)\subseteq Z(x)$ and $z\in N_{A(w)}=\spn(e,w)$. Write $z=\alpha e+\beta w$. Since $x_k=0$, also
$z_k=0$, that is, $(\alpha+\beta\rho_k)e_k=0$. So $\alpha=-\beta\rho_k$ and
$z=-\beta(\rho_ke-w)=-\beta g\,x$. Hence $N_{Z(x)}=\K x$, and $x$ is an EFM by Lemma~\ref{lem:line}.
The same argument with $m$ in place of $k$ shows that $y$ is an EFM.

\emph{Not a positive multiple of $e$.} If $x=ce$ with $c>0$, then $0=x_k=ce_k\ne 0$, which is
impossible. The same holds for $y$ at the index $m$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.6,>=stealth]
  \fill[gray!12] (0,0) -- (1.5,-0.75) -- (1.5,1.0) -- (1.0,1.0) -- cycle;
  \draw[->,gray] (-0.55,0) -- (1.65,0) node[right,black] {$\alpha$};
  \draw[->,gray] (0,-0.85) -- (0,1.0) node[above,black] {$\beta$};
  \draw[thick] (-0.6,0.3) -- (1.5,-0.75) node[right] {\small $z_k=0$ \ ($\rho_k=2$)};
  \draw[thick] (-0.5,-0.5) -- (1.0,1.0) node[above right] {\small $z_m=0$ \ ($\rho_m=-1$)};
  \draw[black!65,dashed] (-0.5,1.0) node[left,black!80] {\small $z_r=0$ \ ($\rho_r=\tfrac12$)} -- (0.4,-0.8);
  \draw[->,very thick] (0,0) -- (0.6667,-0.3333);
  \draw[->,very thick] (0,0) -- (0.3333,0.3333);
  \draw[->,very thick] (0,0) -- (1,0);
  \draw[dashed] (0.6667,-0.3333) -- (1,0) -- (0.3333,0.3333);
  \node[above right] at (1,0) {$e=x+y$};
  \node[below left] at (0.6667,-0.3333) {$x$};
  \node[above left] at (0.3333,0.3333) {$y$};
\end{tikzpicture}
\caption{The plane $\spn(e,w)$ in the coordinates $z=\alpha e+\beta w$. For $r\in T$ the coordinate
$z_r=(\alpha+\beta\rho_r)e_r$ vanishes on the line $\alpha+\rho_r\beta=0$. The lines of the largest ratio
$\rho_k$ and the smallest ratio $\rho_m$ bound the shaded sector, in which every coordinate in $T$
has the sign of $e$ or is zero. Lines for strictly intermediate ratios, such as $\rho_r=\tfrac12$,
miss the interior.
The vectors $x$ and $y$ of Proposition~\ref{prop:split} lie on the two bounding lines, and the dashed
parallelogram shows $x+y=e$ (here $\rho_k=2$, $\rho_m=-1$, $g=3$).}
\label{fig:split}
\end{figure}

\begin{remark}\label{rem:pointed}
When $t=0$ and $\dg e\ge2$, one can impose $\dg e-2$ independent zero constraints on
$D(e)$ at unused reversible coordinates. Such constraints exist by Lemma~\ref{lem:line}.
The resulting plane meets $C$ in a pointed sector, since $e$ is relatively interior there.
The boundary rays are EFMs by the same extra-zero argument as in Proposition~\ref{prop:split}.
For $t>0$ the plane can meet $L$ in a line, giving a half-plane, or lie entirely in $L$,
giving the whole plane. The ratio proof handles all cases.
\scope{This geometric interpretation is conventional.}

\end{remark}

\section{Proof of Theorem~\ref{thm:main}}

(b)$\Rightarrow$(a) is immediate, with $n=2$ in Definition~\ref{def:decomp}.

(a)$\Rightarrow$(c). By Proposition~\ref{prop:necessity}, some summand of a decomposition of $e$ is a good
direction. A good direction $w$ satisfies $Sw=0$ and $w_i=0$ whenever $i\in\Irr$ and $e_i=0$, and its
ratio profile is not constant. This is condition~(c).

(c)$\Rightarrow$(b). A vector as in~(c) is a good direction for $e$. By Lemma~\ref{lem:span} with
$T=\supp e$ there is a good direction $w$ with $N_{A(w)}=\spn(e,w)$. Proposition~\ref{prop:split} with
$T=\supp e$ gives $e=x+y$ with EFMs $x$ and $y$, neither a positive multiple of $e$. Take
$\alpha=\beta=1$.

\emph{Return to the prescribed representatives.}
Take any two-term decomposition $e=\alpha a+\beta b$ as in (b).
If $\supp a\subseteq\supp e$, the sum forces $\supp b\subseteq\supp e$ too.
Lemma~\ref{lem:line} would give $a=u e$ and $b=v e$ with $u,v\le0$ since (b) excludes positive multiples of $e$. This contradicts
$\alpha u+\beta v=1$. Thus some $j$ satisfies $e_j=0$ and
$\alpha a_j=-\beta b_j\ne0$. Necessarily $j$ is reversible.
Both supports therefore differ from $\supp e$. If $\supp a=\supp b$, then $\supp e\subseteq\supp a\cup\supp b=\supp a$. The inclusion is strict at $j$, contradicting the support minimality of $a$.

Now choose $a',b'\in E$ and $u,v>0$ such that $a=u a'$ and $b=v b'$.
Then $e=(\alpha u)a'+(\beta v)b'$ with unchanged supports. Conversely, Wieder's
input condition excludes positive multiples of $e$, since positive rescaling preserves
support. This proves his implication in the same $E$ and establishes the dichotomy.
\hfill$\qed$

\begin{remark}
The initial sum may repeat supports. The proof produces two modes with distinct supports, without requiring either to occur in the initial sum.

\end{remark}

\section{Decomposition by degree}\label{sec:degree}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
(i) Let $T=\supp e\cap\Irr$. We first show that $e$ has a $T$-good direction. If $T=\emptyset$, then $Z(e)\cap\Irr=\Irr$, so
$D(e)=N_{\Irr}=L$ and $\dg e=t$, which is excluded.
So $T\ne\emptyset$. Suppose every $w\in D(e)$ has a constant ratio profile $c(w)$ on $T$. Then
$w-c(w)e$ vanishes on $T$ and, like $w$ and $e$, on $Z(e)\cap\Irr$, hence on all of $\Irr$. So
$w-c(w)e\in L$ and $D(e)\subseteq L+\K e$, which gives $\dg e\le t+1$, a contradiction.

By Lemma~\ref{lem:span} there is a $T$-good direction $w$ with $N_{A(w)}=\spn(e,w)$, and
Proposition~\ref{prop:split} with this $T$ gives $e=x+y$ with EFMs $x,y$, neither a positive multiple of
$e$, and $x_k=0$ for some $k\in T\subseteq\Irr$. By Lemma~\ref{lem:face}, $x$ vanishes on $Z(e)\cap\Irr$,
so $Z(x)\cap\Irr\supseteq(Z(e)\cap\Irr)\cup\{k\}$ and $D(x)\subseteq D(e)$. The inclusion is strict
because $e\in D(e)$ but $e_k\ne 0$. Hence $\dg x<\dg e$, and likewise $\dg y<\dg e$ using $m$.

(ii) Suppose $e=\sum_s\lambda_sv_s$ with $\lambda_s>0$, $v_s\in C$ and $\dg v_s<\dg e\le t+1$ for all $s$.
There is at least one summand, because $e\ne 0$. Every $v_s$ satisfies $L\subseteq D(v_s)$ and
$\dim D(v_s)\le t=\dim L$, so $D(v_s)=L$ and $v_s\in L$. Hence $e\in L$, and as in (i) $D(e)=L$ and
$\dg e=t$. But then $\dg v_s<t=\dim L\le\dg v_s$, a contradiction.
\end{proof}

Together with Theorem~\ref{thm:main}, this gives a complete classification by degree.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
degree of $e$ & decomposable? & two-term decompositions \\
\midrule
$\ge t+2$ & always & both summands can have smaller degree \\
$t+1$ & iff condition (c) & at least one summand has degree $t+1$ \\
$t$ ($e\in L$) & iff condition (c) & both summands have degree $t$ \\
\bottomrule
\end{tabular}
\end{center}

To see why the last two rows hold, observe that the summands of a decomposition of $e$ lie in $D(e)$ by Lemma~\ref{lem:face}, so
their degree is at most $\dg e$. Every vector of $C$ has degree at least $t$, because $L\subseteq D(v)$.
Theorem~\ref{thm:degree}(ii) shows that the summands cannot all have smaller degree than $e$.
\scope{Lean proves these degree bounds and attainment in \lean{degree_table}.}

\begin{corollary}[binary cascade]\label{cor:cascade}
Let $e$ be an EFM with $\dg e\ge t+2$. Applying Theorem~\ref{thm:degree}(i) to $e$, and then repeatedly to
every summand of degree at least $t+2$, gives a binary tree of depth at most $\dg e-t-1$ whose leaves
are EFMs of degree $t$ or $t+1$ in the minimal face of $e$, at most $2^{\dg e-t-1}$ of them, and whose
leaves sum to $e$.
\end{corollary}
\idea{A branch starting at degree $k$ reaches degree $t+1$ or less in at most $k-t-1$ splits.}
\scope{In Lean, \lean{binary_cascade} counts leaves with multiplicity and also covers roots of degree at most $t+1$ at depth zero.}

\begin{proof}
Write $d=\dg e-t-1$. Every split lowers both degrees by at least one, so after at most
$d$ edges the degree is at most $t+1$. A binary tree of depth at most $d$ has at most $2^d$
leaves by induction on $d$. Replacing a parent by its two children preserves the sum, and
Lemma~\ref{lem:face} places every leaf in the minimal face of $e$.
\end{proof}

For real flux cones these leaf degrees are the ones relevant to minimal generating sets
\cite{RohlBockmayr2019,WHB2023}. By
Theorem~\ref{thm:degree}(ii), none of them can be split further into vectors of smaller degree.

\section{Switch reactions, thermodynamics and knockouts}\label{sec:switch}

Section~5 showed that every two-term decomposition involves cancellation outside $\supp e$. In the opening example this happens at the third reaction. For the construction in Section~4 we can read off all such reactions directly from $w$.

Let $w$ and $e=x+y$ be as in Proposition~\ref{prop:split}. Call
\[
  \mathrm{Sw}(w)=\{j\in Z(e): w_j\ne 0\}=Z(e)\setminus A(w)
\]
the \emph{switch set} of the split.

\begin{proposition}\label{prop:switch}
The switch set is nonempty and consists of reversible reactions. For $j\in\mathrm{Sw}(w)$ we have
$e_j=0$ and $x_j=-y_j\ne 0$.
\end{proposition}
\idea{A good direction must leave the support of the target. The split cancels those new coordinates.}
\scope{Lean proves \lean{exists_switch} and \lean{split_switch} for the constructed split, and \lean{weighted_split_switch} for arbitrary two-term decompositions.}

\begin{proof}
It is nonempty by Step~1 of the proof of Lemma~\ref{lem:span}. If $j\in\Irr$ and $e_j=0$, then
$w_j=0$ because $w\in D(e)$, so $j\notin\mathrm{Sw}(w)$. For $j\in Z(e)$, the definitions give
$x_j=-w_j/g$ and $y_j=w_j/g$.
\end{proof}

Write $\Delta_r$ for the Gibbs free energy change of reaction $r$ in its reference direction. A flux $v$ is \emph{sign-feasible} for $\Delta\in\K^{\cR}$ if $v_r\Delta_r<0$ at every active reaction \cite{Beard2002}. Thus forward flux requires $\Delta_r<0$, and reverse flux requires $\Delta_r>0$.

\begin{corollary}\label{cor:thermo}
No vector $\Delta$ makes both $x$ and $y$ sign-feasible.
\end{corollary}
\idea{The two modes require opposite signs of $\Delta_j$ at a switch.}
\scope{Lean proves \lean{switch_sign_incompatible}. This is a strict sign test only. It makes no assertion about the existence of physical concentrations.}

\begin{proof}
For $j\in\mathrm{Sw}(w)$, sign-feasibility would require $x_j\Delta_j<0$ and $-x_j\Delta_j=y_j\Delta_j<0$.
\end{proof}

The EFM $e$ itself places no condition on $\Delta_j$, because $e_j=0$. Thus $e$ combines two modes that
need opposite directions of the switch reaction and cannot run together under one set of metabolite
concentrations.

\begin{corollary}\label{cor:knockout}
Let $j\in\mathrm{Sw}(w)$ and delete reaction $j$, that is, replace $C$ by $C\cap\{v_j=0\}$. Then $e$ is
still an EFM of the new cone, while neither $x$ nor $y$ is a flux vector of the new network.
\end{corollary}
\idea{Restrict the steady-state subspace to a coordinate hyperplane containing the target.}
\scope{Lean proves \lean{knockout_survival} for any unused coordinate on which both other vectors are active.}

\begin{proof}
Since $e_j=0$, the support space of $e$ is unchanged, so $e$ is an EFM of the new cone by
Lemma~\ref{lem:line}. By Proposition~\ref{prop:switch}, $x_j\ne 0\ne y_j$.
\end{proof}

Suppose the aim is to block all nonzero steady-state flux. A set of deletions achieves this exactly when it meets every EFM support, since any surviving nonzero flux contains a minimal feasible support. For such a \emph{cut set} restricted to irreversible reactions, it suffices to check the low-degree EFMs. If $K\subseteq\Irr$ avoids $\supp e$, then by
Lemma~\ref{lem:face} it avoids every summand of every decomposition of $e$, in particular every leaf of
Corollary~\ref{cor:cascade}. So $K\subseteq\Irr$ meets the support of every EFM as soon as it meets the
support of every EFM of degree at most $t+1$. The reverse implication is immediate by restriction.
Example~\ref{ex:toy} shows why the irreversibility assumption matters.
\scope{Lean proves the equivalence in \lean{hits_all_iff_low_degree}.}

\begin{example}\label{ex:toy}
Take metabolites $G,F,X$ and reactions $r_1\colon{\to}G$, $r_2\colon G\rightleftharpoons F$,
$r_3\colon F{\to}$, $r_4\colon F\rightleftharpoons X$, $r_5\colon X{\to}$, $r_6\colon G\to X$, with
$\Irr=\{r_1,r_3,r_5,r_6\}$, so $t=0$. Writing $v_i$ for flux through $r_i$, the free variables $v_3,v_5,v_6$ are nonnegative and
\[
 v_1=v_3+v_5,\qquad v_2=v_3+v_5-v_6,\qquad v_4=v_5-v_6.
\]
The cone is therefore a copy of the nonnegative orthant in three dimensions. Its degree-one
rays are the three axes in these free variables. Up to positive scaling their EFMs are
\[
\begin{array}{rl}
 (1,1,1,0,0,0) & {\to}G\to F{\to}\\
 (1,1,0,1,1,0) & {\to}G\to F\to X{\to}\\
 (0,-1,0,-1,0,1) & G\to X\to F\to G .
\end{array}
\]
All three use $r_2$. The EFM $e=(1,0,0,0,1,1)$ (${\to}G\to X{\to}$) has degree~$2$ and does not use $r_2$. It is the sum of the
last two EFMs of degree~$1$, which cancel on the switch reactions $r_2$ and $r_4$. Deleting $r_2$
therefore hits every EFM of degree at most $t+1$, but the network still carries the flux $e$.
Indeed $v_3=0$ leaves a plane and $v_2=0$ on that plane leaves just $\K e$.
\scope{This example is an exact calculation outside Lean.}
\end{example}

\begin{example}[\emph{E.~coli} core metabolism]\label{ex:ecoli}
We use the core model \rx{e\_coli\_core} \cite{Orth2010} from BiGG \cite{BiGG2016}: 95 reactions,
72 metabolites, $\dim\ker S=28$, $t=0$. We use only stoichiometry and direction constraints. We impose nonnegativity on all 48 reactions
with nonnegative lower bound, allow either sign on the others and drop capacity bounds. In
particular the positive maintenance lower bound for \rx{ATPM} becomes zero. The vectors
below belong to this homogeneous cone and need not obey the original numerical bounds.
Table~\ref{tab:ecoli} lists
an EFM $e$ of degree~$3$ and the split of Theorem~\ref{thm:degree}(i), computed in exact rational
arithmetic.
In $e$, glucose taken up by the phosphotransferase system (\rx{GLCpts}) is oxidised through the
oxidative pentose phosphate pathway (\rx{G6PDH2r}, \rx{PGL}, \rx{GND}). The pentoses return through the
non-oxidative branch (\rx{RPE}, \rx{RPI}, \rx{TKT1}, \rx{TKT2}, \rx{TALA}) to lower glycolysis and
lactate, and NADPH is reoxidised through the transhydrogenases and respiration. The flux through
phosphoglucose isomerase \rx{PGI} is zero.

To check the split from the table, take $w=-x/4$. The ratios $w_r/e_r$ on the twelve active irreversible reactions are
\[
\begin{array}{rl}
0 & \rx{PGL},\ \rx{GND},\ \rx{THD2},\ \rx{NADTRHD},\ \rx{NADH16},\ \rx{CYTBD}\\
-1/6 & \rx{GLCpts}\\
-1/5 & \rx{EX\_lac\_\_D\_e},\ \rx{PPC},\ \rx{PPCK}\\
-1/4 & \rx{PFK},\ \rx{PYK}.
\end{array}
\]
We may take $k=\rx{PGL}$ and $m=\rx{PFK}$. The common zeros already give $N_{A(w)}=\spn(e,w)$, so the loop in Remark~\ref{rem:algo} takes zero rounds. The only switch is \rx{PGI}.

\begin{itemize}[nosep]
\item $x$ (degree 1) carries no pentose phosphate flux. Glucose runs through \rx{PGI} forward ($+2$) and
      glycolysis to lactate, with the futile cycle \rx{PPC}/\rx{PPCK} consuming the ATP.
\item $y$ (degree 2) carries no \rx{PFK} flux. Fructose 6-phosphate from the non-oxidative branch is
      recycled to glucose 6-phosphate by \rx{PGI} in reverse ($-2$), giving the oxidative pentose cycle
      with respiration.
\end{itemize}
By Corollary~\ref{cor:thermo}, the two modes require opposite signs of $\Delta_{\rx{PGI}}$. By
Corollary~\ref{cor:knockout}, deleting \rx{PGI} removes both $x$ and $y$, while $e$ remains an EFM of the
knockout network. An independent rational check of the 35 listed rows gives $Sv=0$ and the required
irreversible signs for $v=e,x,y$. For a column set $B$, compute $|B|-\mathrm{rank}(S_B)$.
On the three supports (sizes $34,17,31$) this gives $1,1,1$, certifying elementarity by
Lemma~\ref{lem:line}. Adding all reversible columns to each support gives nullities $3,1,2$,
respectively, certifying the degrees of $e$, $x$ and $y$. On $\supp e\cup\supp x$ the nullity is two, as required for the plane.
\scope{The rational verification and pathway interpretation lie outside Lean. A separate run
on 150 sampled EFMs recorded a mean of $0.34$ seconds per mode. This timing is a historical
measurement, without a claim of reproducibility across implementations or machines.}

\end{example}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcrrr@{}}
\toprule
reaction & & $e$ & $x$ & $y$ \\
\midrule
\rx{CO2t} & R & $-3$ & $0$ & $-3$ \\
\rx{CYTBD} & I & $6$ & $0$ & $6$ \\
\rx{D\_LACt2} & R & $-5$ & $-4$ & $-1$ \\
\rx{ENO} & R & $5$ & $4$ & $1$ \\
\rx{EX\_co2\_e} & R & $3$ & $0$ & $3$ \\
\rx{EX\_glc\_\_D\_e} & R & $-3$ & $-2$ & $-1$ \\
\rx{EX\_h2o\_e} & R & $3$ & $0$ & $3$ \\
\rx{EX\_h\_e} & R & $5$ & $4$ & $1$ \\
\rx{EX\_lac\_\_D\_e} & I & $5$ & $4$ & $1$ \\
\rx{EX\_o2\_e} & R & $-3$ & $0$ & $-3$ \\
\rx{FBA} & R & $2$ & $2$ & $0$ \\
\rx{G6PDH2r} & R & $3$ & $0$ & $3$ \\
\bottomrule
\end{tabular}
\quad
\begin{tabular}{@{}lcrrr@{}}
\toprule
reaction & & $e$ & $x$ & $y$ \\
\midrule
\rx{GAPD} & R & $5$ & $4$ & $1$ \\
\rx{GLCpts} & I & $3$ & $2$ & $1$ \\
\rx{GND} & I & $3$ & $0$ & $3$ \\
\rx{H2Ot} & R & $-3$ & $0$ & $-3$ \\
\rx{LDH\_D} & R & $-5$ & $-4$ & $-1$ \\
\rx{NADH16} & I & $6$ & $0$ & $6$ \\
\rx{NADTRHD} & I & $21$ & $0$ & $21$ \\
\rx{O2t} & R & $3$ & $0$ & $3$ \\
\rx{PFK} & I & $2$ & $2$ & $0$ \\
\textbf{\rx{PGI}} & R & $\mathbf{0}$ & $\mathbf{2}$ & $\mathbf{-2}$ \\
\rx{PGK} & R & $-5$ & $-4$ & $-1$ \\
\rx{PGL} & I & $3$ & $0$ & $3$ \\
\bottomrule
\end{tabular}
\quad
\begin{tabular}{@{}lcrrr@{}}
\toprule
reaction & & $e$ & $x$ & $y$ \\
\midrule
\rx{PGM} & R & $-5$ & $-4$ & $-1$ \\
\rx{PPC} & I & $5$ & $4$ & $1$ \\
\rx{PPCK} & I & $5$ & $4$ & $1$ \\
\rx{PYK} & I & $2$ & $2$ & $0$ \\
\rx{RPE} & R & $2$ & $0$ & $2$ \\
\rx{RPI} & R & $-1$ & $0$ & $-1$ \\
\rx{TALA} & R & $1$ & $0$ & $1$ \\
\rx{THD2} & I & $15$ & $0$ & $15$ \\
\rx{TKT1} & R & $1$ & $0$ & $1$ \\
\rx{TKT2} & R & $1$ & $0$ & $1$ \\
\rx{TPI} & R & $2$ & $2$ & $0$ \\
 & & & & \\
\bottomrule
\end{tabular}
\caption{The degree-3 EFM $e$ of \rx{e\_coli\_core} from Example~\ref{ex:ecoli} and its split
$e=x+y$ (BiGG identifiers; I irreversible, R reversible; all other reactions are zero in $e$, $x$ and
$y$). The switch reaction \rx{PGI} is in bold.}
\label{tab:ecoli}
\end{table}

\FloatBarrier
\clearpage
\appendix
\section{Formal verification}\label{sec:lean}

The accompanying package uses Lean~4.35.0 with Mathlib~\cite{Lean4,Mathlib}. To inspect the precise statement of Wieder's conjecture, open \lean{Challenge.lean} and look for \lean{wieder_conjecture}. This file gives the definitions and nineteen theorem statements in the namespace \lean{FluxChallenge}. It deliberately leaves the proofs blank.

\lean{Solution.lean} proves these same statements using the library \lean{EFMDecomposition}. The proofs contain no unproved placeholders. The axiom check reports only propositional extensionality, classical choice and soundness of quotients.

For a finite reaction set, Lean allows any ordered field and any steady-state subspace $N$, including $\ker S$. Vector supports in the representative-set theorems use \lean{Function.support}, and subspace dimensions use \lean{finrank}.

The binary tree records its leaves in order, with repetitions. Lean defines the cascade as the smallest relation closed under the leaf and branching rules. Thus a property that holds for a leaf and survives joining two branches holds for the entire cascade.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration (namespace \lean{EFMDecomposition}) \\
\midrule
Section~2, minimal face & \lean{minimal_face_span} \\
Lemma~\ref{lem:line} & \lean{isEFM_iff_line} \\
Lemma~\ref{lem:face} & \lean{face_of_decomposition} \\
Proposition~\ref{prop:necessity} & \lean{good_summand} \\
Lemma~\ref{lem:span} & \lean{exists_good_spanning} \\
Remark~\ref{rem:algo} & \lean{pivot_progress}, \lean{pivot_chain_bound} \\
Proposition~\ref{prop:split} & \lean{explicit_split} \\
Theorem~\ref{thm:main} & \lean{two_decomposition_theorem}, \lean{efm_dichotomy}$^{\dagger}$, \\
 & \lean{decomposable_iff_criterionH} \\
Theorem~\ref{thm:main}, representatives & \lean{split_in_representatives}$^{\dagger}$, \lean{wieder_conjecture} \\
Section~5, cancellation & \lean{weighted_split_switch} \\
Theorem~\ref{thm:degree}(i) & \lean{two_decomposition_lower_degree}, \\
 & \lean{decomposable_of_high_degree}$^{\dagger}$ \\
Theorem~\ref{thm:degree}(ii) & \lean{memo_not_lower_degree} \\
Section~6, degree bounds & \lean{degree_table} \\
Corollary~\ref{cor:cascade} & \lean{binary_cascade} \\
Proposition~\ref{prop:switch} & \lean{exists_switch}$^{\dagger}$, \lean{split_switch}$^{\dagger}$ \\
Corollary~\ref{cor:thermo} & \lean{switch_sign_incompatible} \\
Corollary~\ref{cor:knockout} & \lean{knockout_survival} \\
Section~\ref{sec:switch}, irreversible knockouts & \lean{hits_all_iff_low_degree} \\
\bottomrule
\end{tabular}
\caption{The nineteen unmarked declarations are the comparison targets. A dagger ($\dagger$) marks each of the five additional library results.}
\label{tab:lean}
\end{table}

\FloatBarrier
\paragraph{Scope.}
The field-operation cost discussion,
the pointed-cone interpretation, the exact example calculations and their biological
interpretation, and the historical timing are outside the formal proof.

\paragraph{AI disclosure.}
The author directed the project. The main AI tools were Gemini Neon and GPT Astra 6.3.
Codex assisted with preparing the manuscript and Lean package.

\paragraph{Formal proofs.} \href{https://github.com/lixiviant-ai/palomar-efm-two-decomposition/tree/8cd9352b77f5b6c683c7c9d8dca3437aee7a6d45}{Lean sources and verification instructions on GitHub}.

\end{document}